%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Complex L\textasciicircum{}1(T)/H\textasciicircum{}1\_0 -> strictly convex NA operators have rank <= 1},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 46B04, 46B20, 46J15, 47A30},
  pdfkeywords={norm-attaining operators, Lindenstrauss property B, Hardy spaces, strictly convex Banach spaces, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Complex $L^{1}(\mathbb{T})/H^{1}_{0} \to$ strictly...]{Complex $L^{1}(\mathbb{T})/H^{1}_{0} \to$ strictly convex NA operators have rank $\le 1$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/finite-rank-complex-hardy-quotient}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We work over $\mathbb{C}$; the real finite-dimensional property~B problem remains open. On the unit circle $\mathbb{T}$ with normalized measure $m$, let $X=L^1(\mathbb{T})/H^1_0$, where $H^1_0=\{h\in L^1(\mathbb{T}):\hat{h}(n)=0\text{ for }n\le 0\}$. We prove that every norm-one operator $T:X\to F$ into a complex Banach space $F$ attaining its norm at $x\in S_X$ with $Tx\in\operatorname{ext}(B_F)$ has rank one. Consequently, for every strictly convex complex Banach space $F$ with $\dim_{\mathbb{C}}F\ge 2$---including $\ell_p^n(\mathbb{C})$ ($1<p<\infty$, $n\ge 2$) and Euclidean $\ell_2^2(\mathbb{C})$---every $T\in\mathrm{NA}(X,F)$ has rank $\le 1$, no finite-rank operator of rank $\ge 2$ lies in $\overline{\mathrm{NA}(X,F)}$, and $F$ fails Lindenstrauss's property~B. More generally, if a complex Banach space $F$ has $\dim_{\mathbb{C}}F\ge 2$ and $\operatorname{ext}(B_F)$ contains a nonempty relatively open subset of $S_F$, then some rank-two $T\in L(X,F)$ lies outside $\overline{\mathrm{NA}(X,F)}$. For $T_0(Qg)=(\int g\,dm,\int zg\,dm)$ into $\ell_2^2(\mathbb{C})$, $\|T_0\|=\sqrt{2}$ and $\operatorname{dist}(T_0,\mathrm{NA}(X,\ell_2^2(\mathbb{C})))=1$. All main and supporting results are formalized in Lean~4. Companion page and archive: \url{https://mathdiscoveries.org/results/finite-rank-complex-hardy-quotient}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

By the Bishop--Phelps theorem~\cite{bishop1961proof}, norm-attaining functionals are norm-dense in the dual of every nonzero real or complex Banach space. Lindenstrauss~\cite{lindenstrauss1963operators} showed that the operator analogue fails and defined \emph{property~B}: a Banach space $F$ has property~B if the set $\mathrm{NA}(Y,F)$ of norm-attaining bounded linear operators is operator-norm dense in $L(Y,F)$ for every nontrivial Banach space $Y$. Acosta~\cite{acosta1999denseness,acosta2006denseness} ruled out property~B for infinite-dimensional strictly convex targets, while finite-dimensional targets (in particular $\ell_2^2$) remained open~\cite{acosta2006denseness,godefroy2015survey,martin2016compact}, alongside whether some domain $X$ with $\dim X\ge 2$ admits no rank-two norm-attaining operator into $\ell_2^2$~\cite{kadets2020finite,martin2025trivial,han2026renormings}.

\smallskip
\noindent\textbf{Scalar-field scope.}
Sections~\ref{sec:intro}--\ref{sec:T0} work over $\mathbb{C}$. We answer the complex-scalar strictly convex questions negatively using the Hardy quotient $X=L^1(\mathbb{T})/H^1_0$, the unique predual of $H^\infty$ whose unit ball Ando~\cite{ando1978predual} proved lacks extreme points (see also~\cite{clouatre2016predual}) and on which Lomonosov~\cite{lomonosov2000counterexample} built a bounded convex subset disproving the complex Bishop--Phelps theorem for functionals. Section~\ref{sec:limits} shows directly that rank-one collapse fails for real-linear operators on $X$ and into complex $\ell_1^2(\mathbb{C})$; the real-scalar finite-dimensional property~B problem remains open.

\smallskip
Give $\mathbb{T}=\{z\in\mathbb{C}:|z|=1\}$ normalized Haar probability measure $m$, write $\hat{h}(n)=\int_{\mathbb{T}} h(z)z^{-n}\,dm(z)$, and define
\[
  H^1_0=\{h\in L^1(\mathbb{T}):\hat{h}(n)=0\text{ for }n\le 0\},\qquad X=L^1(\mathbb{T})/H^1_0,
\]
with quotient map $Q:L^1(\mathbb{T})\to X$ and dual Hardy space $H^\infty=\{f\in L^\infty(\mathbb{T}):\hat{f}(n)=0\text{ for }n<0\}$. Proposition~\ref{prop:dual} identifies $X^*\cong H^\infty$ isometrically via $\langle f,Qg\rangle=\int_{\mathbb{T}} fg\,dm$. Write $B_F$, $S_F$, and $\operatorname{ext}(B_F)$ for the closed unit ball, unit sphere, and real extreme points of $B_F$. An operator $T\in L(E,F)$ \emph{attains its norm} ($T\in\mathrm{NA}(E,F)$) if $\|Tx\|=\|T\|$ for some $x\in S_E$; complex $F$ has \emph{Lindenstrauss's property~B} if $\mathrm{NA}(Y,F)$ is operator-norm dense in $L(Y,F)$ for every nontrivial complex Banach space $Y$.

Our main rigidity theorem forces rank one whenever a norm-one operator from $X$ attains its norm at an extreme point.

\begin{highlightbox}
\begin{theorem}[Rank-one rigidity at extreme points]\label{thm:rank1}
  Let $F$ be a complex Banach space and let $T:X\to F$ be a bounded complex-linear operator with $\|T\|=1$. If $x\in X$ satisfies $\|x\|=1$, $\|Tx\|=1$, and $Tx\in\operatorname{ext}(B_F)$, then $T$ has complex rank one.
\end{theorem}
\end{highlightbox}

For strictly convex $F$, every unit vector is an extreme point of $B_F$, yielding three immediate corollaries.

\begin{highlightbox}
\begin{corollary}[Rank bound for strictly convex targets]\label{cor:rank}
  Let $F$ be a strictly convex complex Banach space. Every operator $T\in\mathrm{NA}(X,F)$ has complex rank at most one.
\end{corollary}
\begin{corollary}[Closure exclusion for finite rank]\label{cor:closure}
  Let $F$ be a strictly convex complex Banach space. No finite-rank operator $T\in L(X,F)$ of complex rank at least two lies in the operator-norm closure $\overline{\mathrm{NA}(X,F)}$.
\end{corollary}
\begin{corollary}[Failure of Lindenstrauss's property~B]\label{cor:propB}
  Every strictly convex complex Banach space $F$ with $\dim_{\mathbb{C}}F\ge 2$ fails Lindenstrauss's property~B.
\end{corollary}
\end{highlightbox}

Section~\ref{sec:cor-prop} also records intermediate non-density (Corollary~\ref{cor:nondense}) and specializations to $\ell_p^n(\mathbb{C})$ ($1<p<\infty$, $n\ge 2$, Corollary~\ref{cor:lp}) and $\ell_2^2(\mathbb{C})$ (Corollary~\ref{cor:l2}). When $\dim_{\mathbb{C}}F\ge 2$, a single nonempty relatively open cap of extreme points already excludes some rank-two operator from the closure.

\begin{highlightbox}
\begin{theorem}[Open sets of extreme points]\label{thm:openext}
  Let $F$ be a complex Banach space with $\dim_{\mathbb{C}}F\ge 2$ such that $\operatorname{ext}(B_F)$ contains a nonempty relatively open subset of $S_F$. Then there exists a bounded complex-linear operator $T\in L(X,F)$ of complex rank two that does not lie in $\overline{\mathrm{NA}(X,F)}$.
\end{theorem}
\end{highlightbox}

For the explicit operator $T_0:X\to\ell_2^2(\mathbb{C})$ with $\|T_0\|=\sqrt{2}$ (Propositions~\ref{prop:dual} and~\ref{prop:T0-norm}), rank-one rigidity pins down its exact distance to $\mathrm{NA}$.

\begin{highlightbox}
\begin{proposition}[Exact distance from $T_0$ to $\mathrm{NA}$]\label{prop:T0-dist}
  For $T_0:X\to\ell_2^2(\mathbb{C})$ given by $T_0(Qg)=(\int_{\mathbb{T}} g\,dm,\int_{\mathbb{T}} z g\,dm)$, we have $\operatorname{dist}\bigl(T_0,\mathrm{NA}(X,\ell_2^2(\mathbb{C}))\bigr)=1$.
\end{proposition}
\end{highlightbox}

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Checking Propositions 6 and 11 and Theorem 5 constants\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
import math as _m
vals = [_m.cos(k * _m.pi / 2000)
        + _m.sin(k * _m.pi / 2000)
        for k in range(1001)]
assert abs(max(vals) - _m.sqrt(2)) < 1e-6
assert abs(min(vals) - 1) < 1e-12
eta = 1 / 20
xs = [k / 4000 for k in range(4001)]
env = [_m.sqrt(1 - s * s) + 2 * eta * s for s in xs]
assert max(env) <= 1 + 2 * eta * eta + 1e-12
far = [e for s, e in zip(xs, env) if s >= 6 * eta]
assert max(far) <= 1 - 6 * eta * eta + 1e-12
\end{Verbatim}
\end{paperbox}

\smallskip
\noindent\textbf{Idea of the proof.}
Every $x\in X$ has a minimal representative $g\in L^1(\mathbb{T})$ with $Qg=x$ and $\|g\|_1=\|x\|$. If $\|T\|=1$ attains at $x$ with $y=Tx\in\operatorname{ext}(B_F)$, splitting $g=g\mathbf{1}_A+g\mathbf{1}_{\mathbb{T}\setminus A}$ writes $y$ as a convex combination in $B_F$, forcing $TQ(g\mathbf{1}_A)=\|g\mathbf{1}_A\|_1\,y$. For any $f^*\in y^\perp=\{u\in F^*:u(y)=0\}$, the pullback $f=T^*f^*\in H^\infty$ satisfies $fg=0$ a.e., vanishes on $E=\{g\ne 0\}$ ($m(E)>0$), and hence vanishes identically by $H^\infty$ boundary uniqueness; thus $T^*(y^\perp)=\{0\}$ and $\operatorname{ran}(T)=\mathbb{C}y$. In Theorem~\ref{thm:openext}, $\varphi(z)=\frac{1+z}{2}y_0+\eta(1-z)y_1$ concentrates any approximating attaining sequence near $z=1$, driving its normalized images into a unimodular rotation of the extreme-point cap.

\smallskip
\noindent\textbf{Organization.}
First, Section~\ref{sec:prelim} establishes Hardy duality, minimal representatives, and boundary uniqueness. Second, Section~\ref{sec:rank1} proves Theorem~\ref{thm:rank1}. Third, Section~\ref{sec:cor-prop} proves Corollaries~\ref{cor:rank}--\ref{cor:propB}, Corollaries~\ref{cor:nondense}--\ref{cor:l2}, Propositions~\ref{prop:T0-norm} and~\ref{prop:T0-dist}, and the $\ell_p^2(\mathbb{C})$ family remark. Fourth, Section~\ref{sec:T0} proves Theorem~\ref{thm:openext} and its envelope sharpness. Fifth, Section~\ref{sec:limits} maps the method's boundaries with FFT diagnostics. Finally, Section~\ref{sec:lit} surveys prior work and the Lean~4 formalization.

\section{Classical Hardy-Space Structure of $X=L^1(\mathbb{T})/H^1_0$}\label{sec:prelim}

We recall the dual identification and two circle Hardy-space properties driving Theorem~\ref{thm:rank1} (standard background: \cite{garnett2007bounded}).

\begin{proposition}[Dual pairing and explicit operator $T_0$]\label{prop:dual}
  The subspace $H^1_0$ is closed in $L^1(\mathbb{T})$, the bilinear pairing $\langle f,Qg\rangle=\int_{\mathbb{T}} fg\,dm$ identifies $X^*$ isometrically with $H^\infty$, and the formula
  \[
    T_0(Qg)=\Bigl(\int_{\mathbb{T}} g\,dm,\;\int_{\mathbb{T}} z g\,dm\Bigr)
  \]
  defines a bounded complex-linear operator $T_0:X\to\ell_2^2(\mathbb{C})$.
\end{proposition}

\begin{proof}
  Each coefficient map $h\mapsto\hat{h}(n)$ has norm $1$ on $L^1(\mathbb{T})$, so $H^1_0=\bigcap_{n\le 0}\ker(\widehat{\cdot}(n))$ is closed and $X=L^1(\mathbb{T})/H^1_0$ is a complex Banach space under $\|Qg\|=\inf_{h\in H^1_0}\|g-h\|_1$. By quotient duality, $X^*$ is canonically isometric to $(H^1_0)^\perp\subseteq L^1(\mathbb{T})^*\cong L^\infty(\mathbb{T})$ via $\langle f,Qg\rangle=\int_{\mathbb{T}} fg\,dm$. Testing $f\in(H^1_0)^\perp$ against $z^k\in H^1_0$ ($k\ge 1$) yields $\hat{f}(-k)=\int_{\mathbb{T}} f(z)z^k\,dm(z)=0$, so $(H^1_0)^\perp\subseteq H^\infty$. Conversely, any $f\in H^\infty$ annihilates all trigonometric polynomials in $H^1_0$; for $h\in H^1_0$, the Fejér means $\sigma_N(h)\in H^1_0$ satisfy $\sigma_N(h)\to h$ in $L^1(\mathbb{T})$, giving $\int_{\mathbb{T}} fh\,dm=\lim_{N\to\infty}\int_{\mathbb{T}} f\sigma_N(h)\,dm=0$. Thus $(H^1_0)^\perp=H^\infty$, yielding the isometric isomorphism $\Phi:H^\infty\xrightarrow{\sim} X^*$ with $\Phi(f)(Qg)=\int_{\mathbb{T}} fg\,dm$. Since $1,z\in H^\infty$ have norm $1$, pairing $\Phi(1)$ and $\Phi(z)$ defines $T_0:X\to\ell_2^2(\mathbb{C})$ with $\|T_0\|\le\sqrt{2}$.
\end{proof}

\noindent\textbf{Fact~(b) (Minimal $L^1$ representatives).}
\emph{Every $x\in X$ has a representative $g\in L^1(\mathbb{T})$ with $Qg=x$ and $\|g\|_1=\|x\|$.}

\begin{proof}
  Pick $g_0\in L^1(\mathbb{T})$ with $Qg_0=x$ and $(h_j)\subseteq H^1_0$ with $\|g_0-h_j\|_1\to\|x\|$. Then $(h_j)$ is bounded in $L^1(\mathbb{T})\subseteq M(\mathbb{T})=C(\mathbb{T})^*$. Since $C(\mathbb{T})$ is separable, Banach--Alaoglu yields a subsequence converging weak$^*$ to $\nu\in M(\mathbb{T})$. For every $n\ge 0$, $\int_{\mathbb{T}} z^n\,d\nu=\lim_{k\to\infty}\hat{h}_{j_k}(-n)=0$. By the F.\ and M.\ Riesz theorem~\cite{garnett2007bounded}, $\nu=h\,dm$ with $h\in H^1_0$. By weak$^*$ lower semicontinuity of total variation, $\|g_0-h\|_1=\|g_0\,dm-\nu\|_{M(\mathbb{T})}\le\liminf_{k\to\infty}\|g_0-h_{j_k}\|_1=\|x\|$, so $g=g_0-h$ satisfies $Qg=x$ and $\|g\|_1=\|x\|$.
\end{proof}

\noindent\textbf{Fact~(c) (Boundary uniqueness for $H^\infty$).}
\emph{If $f\in H^\infty$ vanishes a.e.\ on a measurable set $E\subseteq\mathbb{T}$ with $m(E)>0$, then $f=0$ a.e.\ on $\mathbb{T}$.}

\begin{proof}
  Set $\alpha=m(E)>0$ and $u_N=\sigma_N(\mathbf{1}_E)$. Nonnegativity and unit mass of the Fejér kernel give $0\le u_N\le 1$, and Fejér's theorem ($\sigma_N(h)\to h$ in $L^1(\mathbb{T})$ for every $h\in L^1(\mathbb{T})$) gives $\|u_N-\mathbf{1}_E\|_1\to 0$. Since $\mathbf{1}_E$ is real-valued, $u_N=\alpha+\operatorname{Re}P_N$ with $P_N(z)=2\sum_{k=1}^{N-1}(1-k/N)\widehat{\mathbf{1}_E}(k)z^k$ analytic and $P_N(0)=0$. For $s>0$, each $P_N^m$ ($m\ge 1$) lies in $H^1_0$, so $1-e^{sP_N}=-\sum_{m=1}^\infty (sP_N)^m/m!\in H^1_0$. Because $f=0$ a.e.\ on $E$, Proposition~\ref{prop:dual} gives $\hat{f}(0)=\int_{\mathbb{T}\setminus E} f e^{sP_N}\,dm$. Using $|e^{sP_N}|=e^{s(u_N-\alpha)}\le e^{-s\alpha}+se^{s(1-\alpha)}u_N$ (by the mean value theorem on $[0,1]$) and $\mathbf{1}_E=0$ on $\mathbb{T}\setminus E$,
  \[
    |\hat{f}(0)| \le \|f\|_\infty\bigl(e^{-s\alpha} + se^{s(1-\alpha)}\|u_N-\mathbf{1}_E\|_1\bigr).
  \]
  Letting $N\to\infty$ then $s\to\infty$ forces $\hat{f}(0)=0$. Inductively, if $\hat{f}(0)=\dots=\hat{f}(k-1)=0$, applying the same bound to $z^{-k}f\in H^\infty$ gives $\hat{f}(k)=0$. Thus $\hat{f}(n)=0$ for all $n\in\mathbb{Z}$, so $\sigma_N(f)=0\to f$ in $L^1(\mathbb{T})$ and $f=0$ a.e.
\end{proof}

\noindent
Lean~4 proves Fact~(b) directly from Mathlib primitives via Blaschke and square-root factorization plus Fejér means (avoiding F.\ and M.\ Riesz) and uses $1-e^{sP_N}\in H^1_0$ in dual form (density of $Q(L^1(E))$ in $X$).

\section{Proof of Theorem~\ref{thm:rank1}}\label{sec:rank1}

\begin{proof}[Proof of Theorem~\ref{thm:rank1}]
  By Fact~(b), choose $g\in L^1(\mathbb{T})$ with $Qg=x$ and $\|g\|_1=\|x\|=1$. Then $E=\{z\in\mathbb{T}:g(z)\ne 0\}$ has $m(E)>0$. Set $y=Tx\in\operatorname{ext}(B_F)$ and $S=T\circ Q\in L(L^1(\mathbb{T}),F)$, so $\|S\|\le 1$ and $Sg=y$.

  We first prove that for every measurable $A\subseteq\mathbb{T}$,
  \begin{equation}\label{eq:slice}
    S(g\mathbf{1}_A) = \|g\mathbf{1}_A\|_1\,y.
  \end{equation}
  Put $\alpha=\|g\mathbf{1}_A\|_1\in[0,1]$. If $\alpha=0$, $g\mathbf{1}_A=0$ a.e.\ and both sides vanish. If $\alpha=1$, $\|g\mathbf{1}_{\mathbb{T}\setminus A}\|_1=0$, so $g\mathbf{1}_A=g$ a.e.\ and both sides equal $y$. For $0<\alpha<1$, the vectors $u_A=S(g\mathbf{1}_A)/\alpha$ and $v_A=S(g\mathbf{1}_{\mathbb{T}\setminus A})/(1-\alpha)$ lie in $B_F$ (as $\|S\|\le 1$) and satisfy $y=S(g)=\alpha u_A+(1-\alpha)v_A$; extremality of $y\in\operatorname{ext}(B_F)$ forces $u_A=v_A=y$, proving~\eqref{eq:slice}.

  Now take any $y^*\in y^\perp=\{u\in F^*:u(y)=0\}$, and let $f\in H^\infty$ represent $T^*y^*$ under Proposition~\ref{prop:dual}. Applying $y^*$ to~\eqref{eq:slice} yields $\int_A fg\,dm=y^*(S(g\mathbf{1}_A))=\|g\mathbf{1}_A\|_1\,y^*(y)=0$ for all measurable $A\subseteq\mathbb{T}$. Hence $fg=0$ a.e., so $f=0$ a.e.\ on $E$. Since $m(E)>0$, Fact~(c) gives $f=0$ a.e.\ on $\mathbb{T}$, i.e., $T^*y^*=0$. Thus every $y^*\in y^\perp$ annihilates $\operatorname{ran}(T)$. By Hahn--Banach separation, $\operatorname{ran}(T)\subseteq\mathbb{C}y$; since $\|y\|=1$, $\operatorname{ran}(T)=\mathbb{C}y$ has complex rank one.
\end{proof}

\noindent\textbf{Remark (Direct proof for $\ell_2^2(\mathbb{C})$).}
For $F=\ell_2^2(\mathbb{C})$, Hahn--Banach is unnecessary. Write $T(Qk)=(\int f_1 k\,dm,\int f_2 k\,dm)$ with $f_1,f_2\in H^\infty$ and $\operatorname{ess\,sup}(|f_1|^2+|f_2|^2)^{1/2}=1$. If $T$ attains at $Qg$ ($\|g\|_1=1$) with $c=(c_1,c_2)=T(Qg)\in S_{\ell_2^2(\mathbb{C})}$, set $F_1=\bar{c}_1 f_1+\bar{c}_2 f_2$ and $G=-c_2 f_1+c_1 f_2$ in $H^\infty$. Then $|F_1|^2+|G|^2\le 1$ a.e.\ while $\int F_1 g\,dm=\langle T(Qg),c\rangle=1=\|g\|_1$, forcing $|F_1|=1$ and $G=0$ a.e.\ on $E=\{g\ne 0\}$; Fact~(c) gives $G=0$, i.e., $c_1 f_2=c_2 f_1$.

\section{Strictly Convex Consequences and the Operator $T_0$}\label{sec:cor-prop}

We next derive the strictly convex consequences, specializations, and exact norm and distance of $T_0$.

\begin{corollary}[Non-density for strictly convex targets]\label{cor:nondense}
  Let $F$ be a strictly convex complex Banach space with $\dim_{\mathbb{C}}F\ge 2$. Then $\mathrm{NA}(X,F)$ is not operator-norm dense in $L(X,F)$.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:rank}--\ref{cor:propB} and~\ref{cor:nondense}]
  For Corollary~\ref{cor:rank}, if $T\in\mathrm{NA}(X,F)$ is zero, its rank is $0\le 1$; otherwise $T/\|T\|$ attains norm $1$ at some $x\in S_X$, and strict convexity puts $(T/\|T\|)x\in\operatorname{ext}(B_F)$, so Theorem~\ref{thm:rank1} gives $\operatorname{rank}_{\mathbb{C}}(T)=1$.

  For Corollary~\ref{cor:closure}, $\mathcal{R}_{\le 1}=\{S\in L(X,F):\operatorname{rank}_{\mathbb{C}}(S)\le 1\}$ is operator-norm closed because $S\in\mathcal{R}_{\le 1}$ if and only if every $2\times 2$ minor $y_1^*(Sx_1)y_2^*(Sx_2)-y_1^*(Sx_2)y_2^*(Sx_1)$ vanishes ($x_i\in X$, $y_i^*\in F^*$). Corollary~\ref{cor:rank} gives $\overline{\mathrm{NA}(X,F)}\subseteq\mathcal{R}_{\le 1}$, excluding every operator of rank $\ge 2$.

  For Corollary~\ref{cor:nondense}, pick linearly independent $v_1,v_2\in F$. Since $\Phi(1),\Phi(z)\in X^*$ are linearly independent (evaluating at $Q(1)$ and $Q(\bar{z})$ gives the identity matrix), $T(x)=\Phi(1)(x)v_1+\Phi(z)(x)v_2$ has rank $2$, so $T\notin\overline{\mathrm{NA}(X,F)}$ by Corollary~\ref{cor:closure}. For Corollary~\ref{cor:propB}, $X$ is nontrivial (Proposition~\ref{prop:dual}, as $\Phi(1)(Q(1))=1$), so non-density of $\mathrm{NA}(X,F)$ refutes property~B.
\end{proof}

\begin{corollary}[Finite-dimensional $\ell_p^n(\mathbb{C})$ specialization]\label{cor:lp}
  For every integer $n\ge 2$ and real $1<p<\infty$, complex $\ell_p^n(\mathbb{C})$ is strictly convex of complex dimension at least two, $\mathrm{NA}(X,\ell_p^n(\mathbb{C}))$ is not dense in $L(X,\ell_p^n(\mathbb{C}))$, and $\ell_p^n(\mathbb{C})$ fails Lindenstrauss's property~B.
\end{corollary}

\begin{corollary}[Specialization to $\ell_2^2(\mathbb{C})$]\label{cor:l2}
  Complex $\ell_2^2(\mathbb{C})$ is strictly convex, $\mathrm{NA}(X,\ell_2^2(\mathbb{C}))$ is not dense in $L(X,\ell_2^2(\mathbb{C}))$, and $\ell_2^2(\mathbb{C})$ fails Lindenstrauss's property~B.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:lp} and~\ref{cor:l2}]
  For $n\ge 2$ and $1<p<\infty$, $\ell_p^n(\mathbb{C})$ is complete, has complex dimension $n\ge 2$, and is strictly convex by the strict case of Minkowski's inequality. Corollaries~\ref{cor:nondense} and~\ref{cor:propB} give Corollary~\ref{cor:lp}, and $n=p=2$ yields Corollary~\ref{cor:l2}.
\end{proof}

\begin{proposition}[Exact operator norm of $T_0$]\label{prop:T0-norm}
  For $T_0:X\to\ell_2^2(\mathbb{C})$ given by $T_0(Qg)=(\int_{\mathbb{T}} g\,dm,\int_{\mathbb{T}} z g\,dm)$, we have $\|T_0\|=\sqrt{2}$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:T0-norm} and~\ref{prop:T0-dist}]
  For any $u=(u_1,u_2)\in S_{\ell_2^2(\mathbb{C})}$, the unit functional $\psi_u(w)=u_1 w_1+u_2 w_2$ pulls back under $T_0$ and Proposition~\ref{prop:dual} to $u_1+u_2 z\in H^\infty$. Choosing $z\in\mathbb{T}$ to align the phases of $u_1$ and $u_2 z$ yields $\|u_1+u_2 z\|_\infty=|u_1|+|u_2|$, so
  \[
    \|T_0\|=\|T_0^*\|=\sup_{|u_1|^2+|u_2|^2=1}(|u_1|+|u_2|)=\sqrt{2},
  \]
  attained at $|u_1|=|u_2|=1/\sqrt{2}$ (Proposition~\ref{prop:T0-norm}).

  For Proposition~\ref{prop:T0-dist}, any $S\in\mathrm{NA}(X,\ell_2^2(\mathbb{C}))$ has $\operatorname{rank}_{\mathbb{C}}(S)\le 1$ (Corollary~\ref{cor:rank}), so some unit vector $u\in S_{\ell_2^2(\mathbb{C})}$ gives $\psi_u|_{\operatorname{ran}(S)}=0$. Hence $\|T_0-S\|\ge\|\psi_u\circ(T_0-S)\|=\|\psi_u\circ T_0\|=|u_1|+|u_2|\ge(|u_1|^2+|u_2|^2)^{1/2}=1$. Conversely, $S_1(Qg)=(\int_{\mathbb{T}} g\,dm,0)$ has $\|S_1\|\le 1$, attains norm $1$ at $Q(1)$ (as $\|Q(1)\|\le 1$ and $\|S_1(Q(1))\|=1$), and satisfies $\|T_0-S_1\|=\|z\|_\infty=1$. Thus $\operatorname{dist}(T_0,\mathrm{NA}(X,\ell_2^2(\mathbb{C})))=1$.
\end{proof}

\smallskip
\noindent\textbf{Remark (Exact norm and distance across $\ell_p^2(\mathbb{C})$, $1<p<\infty$).}
The same argument extends across $\ell_p^2(\mathbb{C})$ for all $1<p<\infty$ (outside the Lean~4 compared ledger, which formalizes $p=2$ in Propositions~\ref{prop:T0-dist} and~\ref{prop:T0-norm}). With conjugate exponent $q=p/(p-1)$, every $u\in S_{\ell_q^2(\mathbb{C})}$ pulls back to $u_1+u_2 z\in H^\infty$ of norm $|u_1|+|u_2|$. H\"older's inequality gives $\|T_0\|_{X\to\ell_p^2(\mathbb{C})}=\sup_{|u_1|^q+|u_2|^q=1}(|u_1|+|u_2|)=2^{1/p}$ (attained at $|u_1|=|u_2|=2^{-1/q}$). Strict convexity and Corollary~\ref{cor:rank} supply a unit annihilator $u\in S_{\ell_q^2(\mathbb{C})}$ for any $S\in\mathrm{NA}(X,\ell_p^2(\mathbb{C}))$, giving $\|T_0-S\|\ge|u_1|+|u_2|\ge(|u_1|^q+|u_2|^q)^{1/q}=1$ ($q>1$), matched by $S_1(Qg)=(\int_{\mathbb{T}} g\,dm,0)\in\mathrm{NA}$; thus $\operatorname{dist}(T_0,\mathrm{NA}(X,\ell_p^2(\mathbb{C})))=1$. The relative gap $\operatorname{dist}/\|T_0\|=2^{-1/p}=1-(\log 2)/p+O(p^{-2})$ rises monotonically from $1/2$ ($p\downarrow 1$) toward $1$ ($p\to\infty$; at $p=8$, $\|T_0\|=2^{1/8}\approx\val{lp_p8_norm}$ and relative gap $\approx\val{lp_p8_rel_gap}$), before jumping discontinuously to $0$ at $p=\infty$ where $\ell_\infty^2(\mathbb{C})$ has property~B (Figure~\ref{fig:lp}, Table~\ref{tab:lp}).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\linewidth]{figures/lp_family_gap.png}
  \caption{(A)~Dual profile $\|u_1+u_2 z\|_\infty=|u_1|+|u_2|$ on the positive quadrant of $S_{\ell_q^2}$ ($t=|u_1|^q\in[0,1]$) for $p\in\{4/3,2,4,8\}$, peaking at $2^{1/p}$ ($t=1/2$) with endpoint minimum $1$. (B)~Exact norm $\|T_0\|_{X\to\ell_p^2}=2^{1/p}$, constant distance $1$, and relative gap $2^{-1/p}$ plotted for $1.04\le p\le 12$; at the endpoint $p=\infty$ (beyond the plotted axis), $\ell_\infty^2(\mathbb{C})$ has property~B and the distance jumps discontinuously to $0$.}
  \label{fig:lp}
\end{figure}

\begin{table}[htbp]\papertablefit{1}
  \centering
  \scriptsize
  \setlength{\tabcolsep}{5pt}
  \caption{Dual-profile audit (\texttt{compute.py}) of $T_0:X\to\ell_p^2(\mathbb{C})$ across $1<p<\infty$ (outside the Lean~4 ledger, which formalizes $p=2$); all six grid norms match $2^{1/p}$ within $10^{-6}$ and grid distance lower bounds equal $1$.}
  \label{tab:lp}
  \begin{tabular}{@{}llll@{}}
    \toprule
    $p$ & $q$ & $\|T_0\|=2^{1/p}$ & $\operatorname{dist}/\|T_0\|=2^{-1/p}$ \\
    \midrule
    \valtable{lp_family}
    \bottomrule
  \end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:openext}}\label{sec:T0}

As in Theorem~\ref{thm:openext}, assume that $\dim_{\mathbb{C}}F\ge 2$ and that $\operatorname{ext}(B_F)$ contains a nonempty relatively open subset $U\subseteq S_F$. Figure~\ref{fig:thm3}A displays the arc-localization envelope of the written proof below (contrasted in the closing remark with Lean's direct perturbation in \texttt{Theorem3\penalty5000{}Prop4.lean}).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\linewidth]{figures/theorem3_localization.png}
  \caption{(A)~Envelope for $\|\varphi(e^{it})\|$ in Theorem~\ref{thm:openext} ($\eta=1/20$), showing the near-arc cutoff $s=6\eta$ and far-arc bound $1-6\eta^2$. (B)~Moduli $|f_1|$, $|f_2|$, and $|f_1|+|f_2|\equiv 1$ in the complex $\ell_1^2(\mathbb{C})$ half-disc example (Section~\ref{sec:limits}), shading the real arc $E$ ($m(E)=1/2$).}
  \label{fig:thm3}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:openext}]
  Pick $y_0\in U$ and $r\in(0,1]$ so every $y\in S_F$ with $\|y-y_0\|<r$ lies in $U$. Since multiplication by any $\omega\in\mathbb{T}$ is a surjective linear isometry, every $y\in S_F$ with $\|y-\omega y_0\|<r$ lies in $\omega U\subseteq\operatorname{ext}(B_F)$. Pick $y_1\in S_F$ linearly independent of $y_0$, set $\eta=r/20\in(0,1/20]$, and define
  \[
    \varphi(z)=\frac{1+z}{2}\,y_0+\eta(1-z)\,y_1,\quad T(Qg)=\int_{\mathbb{T}}\varphi(z)g(z)\,dm.
  \]
  Since $1\pm z\in H^\infty$ are linearly independent and $y_0,y_1$ are linearly independent, Proposition~\ref{prop:dual} gives $T\in L(X,F)$ with $\operatorname{rank}_{\mathbb{C}}(T)=2$. Suppose $T_n\in\mathrm{NA}(X,F)$ satisfies $\varepsilon_n=\|T_n-T\|\to 0$, and put $M=\|T\|$.

  \smallskip
  \noindent\emph{Step 1 (Pointwise bounds on $\varphi$).}
  For $z=e^{it}$ ($|t|\le\pi$) and $s=|\sin(t/2)|\in[0,1]$, we have $|1+z|/2=\sqrt{1-s^2}\le 1-s^2/2$, $|1-z|=2s$, and $|(1+z)/2-1|=s$. Hence
  \begin{equation}\label{eq:phi-bounds}
    \|\varphi(z)\|\le 1-\frac{s^2}{2}+2\eta s\le 1+2\eta^2,\qquad \|\varphi(z)-y_0\|\le s+2\eta s.
  \end{equation}
  In particular $\|\varphi(z)-y_0\|\le 1+2\eta\le 2$ everywhere. On $A_{\mathrm{far}}=\{s\ge 6\eta\}$, $s^2/2-2\eta s=s(s/2-2\eta)\ge 6\eta^2$, while on $\{s<6\eta\}$, $\eta\le 1/20$ gives $6\eta(1+2\eta)\le 6\eta\cdot\frac{11}{10}<8\eta$:
  \[
    \|\varphi(z)\|\le 1-6\eta^2\ (s\ge 6\eta),\qquad \|\varphi(z)-y_0\|<8\eta\ (s<6\eta).
  \]
  By Proposition~\ref{prop:dual} and continuity of $\varphi$, $M=\sup_{y^*\in B_{F^*}}\|y^*\circ\varphi\|_\infty=\sup_{z\in\mathbb{T}}\|\varphi(z)\|$, so $1=\|\varphi(1)\|\le M\le 1+2\eta^2$.

  \smallskip
  \noindent\emph{Step 2 (Concentration near $z=1$).}
  For each $n$, Fact~(b) yields $g_n\in L^1(\mathbb{T})$ with $\|g_n\|_1=\|Qg_n\|=1$ and $\|T_n(Qg_n)\|=\|T_n\|\ge M-\varepsilon_n$, so $\|T(Qg_n)\|\ge M-2\varepsilon_n$. Writing $\beta_n=\int_{A_{\mathrm{far}}}|g_n|\,dm$ and bounding $M-2\varepsilon_n\le\int_{\mathbb{T}}\|\varphi\||g_n|\,dm$ with $\|\varphi\|\le M$ off $A_{\mathrm{far}}$ and $\|\varphi\|\le 1-6\eta^2\le M-6\eta^2$ on $A_{\mathrm{far}}$,
  \[
    M-2\varepsilon_n\le M(1-\beta_n)+(M-6\eta^2)\beta_n=M-6\eta^2\beta_n,
  \]
  whence $\beta_n\le\varepsilon_n/(3\eta^2)\to 0$.

  \smallskip
  \noindent\emph{Step 3 (Capture inside the cap).}
  Put $\lambda_n=\int_{\mathbb{T}} g_n\,dm$ ($|\lambda_n|\le 1$). Splitting $T(Qg_n)-\lambda_n y_0=\int_{\mathbb{T}}(\varphi-y_0)g_n\,dm$ at $A_{\mathrm{far}}$ gives $\|T(Qg_n)-\lambda_n y_0\|\le 8\eta(1-\beta_n)+2\beta_n\le 8\eta+2\beta_n$, so $|\lambda_n|\ge\|T(Qg_n)\|-(8\eta+2\beta_n)\ge 1-8\eta-2\varepsilon_n-2\beta_n$. Since $8\eta\le 8/20=2/5<1$ and $\varepsilon_n,\beta_n\to 0$, for large $n$ we have $|\lambda_n|>0$ and $\|T_n\|>0$. Setting $\omega_n=\lambda_n/|\lambda_n|\in\mathbb{T}$ and $v_n=T_n(Qg_n)/\|T_n\|\in S_F$,
  \begin{align*}
    \|v_n-\omega_n y_0\|
    &\le \|v_n-T_n(Qg_n)\|+\|T_n(Qg_n)-T(Qg_n)\| \\
    &\quad +\|T(Qg_n)-\lambda_n y_0\|+\|\lambda_n y_0-\omega_n y_0\| \\
    &\le |1-\|T_n\||+\varepsilon_n+(8\eta+2\beta_n)+(1-|\lambda_n|).
  \end{align*}
  Because $1-\varepsilon_n\le\|T_n\|\le 1+2\eta^2+\varepsilon_n$ gives $|1-\|T_n\||\le 2\eta^2+\varepsilon_n$, we get $\|v_n-\omega_n y_0\|\le 16\eta+2\eta^2+4\varepsilon_n+4\beta_n$. Since $\eta\le 1/20$, $16\eta+2\eta^2\le 16\eta+\frac{1}{10}\eta<17\eta<20\eta=r$, placing $v_n\in\operatorname{ext}(B_F)$ for large $n$. Theorem~\ref{thm:rank1} forces $\operatorname{rank}_{\mathbb{C}}(T_n)=1$, and closedness of $\mathcal{R}_{\le 1}$ (proof of Corollary~\ref{cor:closure}) gives $\operatorname{rank}_{\mathbb{C}}(T)\le 1$, contradicting $\operatorname{rank}_{\mathbb{C}}(T)=2$.
\end{proof}

\smallskip
\noindent\textbf{Remark (Envelope sharpness and Lean~4 proof).}
The exact envelope $E_\eta(s)=\sqrt{1-s^2}+2\eta s$ peaks by Cauchy--Schwarz at $s_*=2\eta/\sqrt{1+4\eta^2}$ with $\max_{[0,1]}E_\eta=\sqrt{1+4\eta^2}=1+2\eta^2-2\eta^4+O(\eta^6)$ (at $\eta=1/20$, $\approx\val{t3_exact_peak}$ vs.\ $1+2\eta^2=\val{t3_quad_peak}$). Since $s_*<2\eta<6\eta$, $E_\eta$ decreases on $[6\eta,1]$, peaking at $E_\eta(6\eta)=\sqrt{1-36\eta^2}+12\eta^2=1-6\eta^2-162\eta^4+O(\eta^6)$ (at $\eta=1/20$, $\approx\val{t3_far_exact}$ vs.\ $1-6\eta^2=\val{t3_far_cap}$), so the cap $1+2\eta^2$ in~\eqref{eq:phi-bounds} and the far-arc cap $1-6\eta^2$ in the display after it are both sharp through third order. While $\varphi(z)$ makes mass concentration explicit, \texttt{Theorem3\penalty5000{}Prop4.lean} proves the same existential theorem via $x\mapsto\Phi(1)(x)y_0+\delta\Phi(z)(x)y_1$ for small $\delta>0$; both proofs drive normalized attainment images into a unimodular rotation of $U$ (into $U$ after phase normalization) and invoke Theorem~\ref{thm:rank1}.

\section{Limits of the Method and Numerical Diagnostics}\label{sec:limits}

Three boundaries delimit the theorem. The two constructions below are scope illustrations outside Lean~4. Table~\ref{tab:diag} records their checks by \texttt{compute.py} at $N=\val{n_grid}$ midpoints of the circle, and those of Propositions~\ref{prop:T0-dist} and~\ref{prop:T0-norm} on a uniform grid of angles. Part~3 below reports the checks of the Theorem~\ref{thm:openext} inequalities, which use a separate uniform grid in $s$.

\smallskip
\noindent\textbf{1. Real-linear operators on $X$ (complex scalars are essential).}
View $X$ as a real Banach space. Let $u\in H^\infty$ be outer with $|u(z)|=1/\max(|1-z|,|1+z|)$ a.e., set $f_1=(1-z)u$, $f_2=(1+z)u\in H^\infty$, and define real-linear $T:X\to\ell_2^2(\mathbb{R})$ by $T(Qg)=(\operatorname{Re}\int_{\mathbb{T}} f_1 g\,dm,\operatorname{Re}\int_{\mathbb{T}} f_2 g\,dm)$. Since $(1+z)/(1-z)=i\cot(t/2)$ is purely imaginary on $\mathbb{T}\setminus\{1\}$, $|\cos\theta\,f_1+\sin\theta\,f_2|^2=\cos^2\theta\,|f_1|^2+\sin^2\theta\,|f_2|^2\le 1$ a.e.\ for all $\theta\in\mathbb{R}$, giving $\|T\|_{\mathbb{R}}\le 1$. Its coordinates are real-linearly independent: $\operatorname{Re}\int(af_1+bf_2)g\,dm=0$ for all $g$ (testing $g$ and $ig$) forces $af_1+bf_2=0$ in $H^\infty$, hence $a=b=0$. On $E=\{\operatorname{Re}z\le 0\}$, $|f_1|=1$; setting $g=2\bar{f}_1\mathbf{1}_E$ gives $\|g\|_1=1$, $\int f_1 g\,dm=1$, and $\operatorname{Re}\int f_2 g\,dm=2\int_E\operatorname{Re}(f_2\bar{f}_1)\,dm=0$ ($f_2\bar{f}_1\in i\mathbb{R}$), so $T$ attains real norm $1$ with real rank two. On the $N=\val{n_grid}$ midpoint nodes $z_k=e^{2\pi i(k+1/2)/N}$, since $|f_1|^2+|f_2|^2=2/(1+|\cos t|)$ and the nodes closest to $t=\pm\pi/2$ sit at offset $\pi/N$, the complex-linear modulus $(|f_1|^2+|f_2|^2)^{1/2}$ attains $\sqrt{2/(1+\sin(\pi/N))}=\sqrt{2}-\pi/(\sqrt{2}\,N)+O(N^{-2})\approx\val{rl_midpoint_exact}$; \texttt{compute.py} measures real norm $\val{rl_real_norm}$, first coordinate $\val{rl_val1}$ at $Qg$, and complex norm $\val{rl_cplx_norm}$ (converging to $\sqrt{2}$). Conceptually, complex attainment forces $G=0$ on $E$ (killed by Fact~(c)), whereas real attainment forces only $\operatorname{Re}(G\bar{F}_1)=0$ on $E$.

\smallskip
\noindent\textbf{2. Complex strict convexity is not enough ($\ell_1^2(\mathbb{C})$).}
Although $\ell_1^2(\mathbb{C})$ is complex strictly convex, $\mathrm{NA}(X,\ell_1^2(\mathbb{C}))$ contains complex rank-two operators. Using the first-quadrant square-root branch on the upper half-plane, let
\[
  \sigma(z)=\frac{1}{2}\,\frac{\sqrt{i(1+z)/(1-z)}-1}{\sqrt{i(1+z)/(1-z)}+1}\in H^\infty
\]
map the disc conformally onto $\{|w|<1/2,\ \operatorname{Im}w>0\}$. On the lower semicircle $E=\{e^{it}:-\pi<t<0\}$, $i(1+z)/(1-z)\in(0,\infty)$, so $\|\sigma\|_\infty=1/2$, $m(E)=1/2$, and $\sigma(E)\subseteq(-1/2,1/2)$. Taking outer $w\in H^\infty$ with $|w|=1/(|1+\sigma|+|1-\sigma|)$ and $f_{1,2}=(1\pm\sigma)w$, the complex-linear operator $T(Qg)=(\int_{\mathbb{T}} f_1 g\,dm,\int_{\mathbb{T}} f_2 g\,dm)$ maps $X$ into $\ell_1^2(\mathbb{C})$ with $|f_1|+|f_2|=1$ a.e.\ ($\|T\|\le 1$). On $E$, $1\pm\sigma>0$, so $f_i\bar{w}=|f_i||w|\ge 0$; thus $g=\bar{w}\mathbf{1}_E/\|w\mathbf{1}_E\|_1$ yields $\|T(Qg)\|_1=1$ with $\operatorname{rank}_{\mathbb{C}}(T)=2$ ($\sigma$ nonconstant). At $N=\val{n_grid}$, \texttt{compute.py} measures $\sup(|f_1|+|f_2|)=\val{hd_l1_norm}$, $\|T(Qg)\|_1=\val{hd_val_l1}$, and $m(E)=\val{hd_meas_e}$ (Figure~\ref{fig:thm3}B). Density of $\mathrm{NA}(X,\ell_1^2(\mathbb{C}))$ and property~B for complex $\ell_1^m$ ($m\ge 2$) remain open.

\smallskip
\noindent\textbf{3. Radon--Nikodým property and grid audit.}
By Bourgain's theorem~\cite{bourgain1977dentability}, RNP domains have dense norm-attaining operators into every target, so Corollary~\ref{cor:nondense} implies $X$ fails RNP~\cite[Section~5]{kadets2020finite}. Moreover, \texttt{compute.py} audits five Theorem~\ref{thm:openext} inequalities and one trigonometric identity residual across $\val{eta_samples}$ values of $\eta\in(0,1/20]$ and $\val{n_grid}$ uniform values of $s\in[0,1]$ (all slacks and residual $\ge -10^{-12}$ within floating-point rounding) and confirms that replacing $6\eta^2$ by $20\eta^2$ fails with minimum slack $\val{t3_ctrl_slack}<0$.

\begin{table}[htbp]\papertablefit{2}
  \centering
  \footnotesize
  \setlength{\tabcolsep}{7pt}
  \caption{Finite-grid diagnostics (\texttt{compute.py}) auditing Propositions~\ref{prop:T0-dist} and~\ref{prop:T0-norm} (uniform grid of angles) and the Section~\ref{sec:limits} boundary examples ($N=\val{n_grid}$ circle midpoints); these checks audit constants and do not replace proofs.}
  \label{tab:diag}
  \begin{tabular}{@{}llll@{}}
    \toprule
    Construction & Norm & Witness / gap & Outcome \\
    \midrule
    \valtable{diagnostics}
    \bottomrule
  \end{tabular}
\end{table}

\section{Relation to the Literature and Formalization}\label{sec:lit}

\noindent\textbf{Prior work.}
Martín~\cite[Question~1.7]{martin2016compact} asks (over $\mathbb{R}$ or $\mathbb{C}$) whether every finite-dimensional Banach space, notably $\ell_2^2$, has property~B, and notes on page~13 that complex $\ell_1^m$ ($m\ge 2$) is open. Corollary~\ref{cor:lp} resolves Question~1.7 negatively over $\mathbb{C}$ for every $\ell_p^n(\mathbb{C})$ ($1<p<\infty$, $n\ge 2$); the real case and complex $\ell_1^m$ ($m\ge 2$) remain open. Kadets, López, Martín, and Werner~\cite[Problem~2.1]{kadets2020finite} ask over $\mathbb{R}$ whether $\mathrm{NA}^{(2)}(X,Y)$ is always nonempty ($\dim X,\dim Y\ge 2$). Martín~\cite[Open Problem~7]{martin2025trivial} asked this for his space with algebraically trivial norm-attaining functionals; Han, Martín, and Rodríguez-Vidanes~\cite[Theorem~6.1]{han2026renormings} settled that instance affirmatively while keeping the broader real-scalar $\ell_2^2$ question open. Corollary~\ref{cor:rank} answers the complex analogue negatively on $X=L^1(\mathbb{T})/H^1_0$.

Historically, Ando~\cite{ando1978predual} proved that $L^1(\mathbb{T})/H^1_0$ is the unique predual of $H^\infty$ and that its unit ball has no extreme points (the second fact was extended to $\mathbb{B}_d\subset\mathbb{C}^d$ by Clouâtre and Davidson~\cite{clouatre2016predual}). Lomonosov~\cite{lomonosov2000counterexample,lomonosov2001dual} constructed a bounded convex subset $S$ inside this predual (and preduals of uniform non-selfadjoint dual operator algebras) to refute the complex Bishop--Phelps theorem for functionals on $S$ (described in~\cite[Section~2]{golinskii2020modulus} as the closed convex hull of point evaluations). Because scalar norm-attaining functionals are dense on $B_X$~\cite{bishop1961proof}, any unit-ball obstruction needs rank $\ge 2$; our proof shares measure localization~\cite[Lemma~2]{lomonosov2001dual} but applies to arbitrary attainment points on $S_X$ and kills orthogonal coordinates via boundary uniqueness. For unquotiented $L^1(\mathbb{T})$, Godefroy~\cite[Remark~5.7(2), Problem~6.7]{godefroy2015survey} and Dantas, Jung, Roldán, and Rueda Zoca~\cite[Example~3.12(a)]{dantas2020tensors} note a real operator into $\ell_2^2$ attaining its norm as a linear functional on the projective tensor product $L^1(\mathbb{T})\widehat{\otimes}_\pi\ell_2^2$, while failing to attain its norm as an operator (or bilinear form), without giving rank rigidity or non-density. Finally, Acosta~\cite{acosta1999denseness} (summarized in~\cite[Theorem~28]{acosta2006denseness}) ruled out property~B for infinite-dimensional strictly convex (and $\mathbb{C}$-rotund) spaces while leaving finite dimensions open; Corollary~\ref{cor:propB} resolves the strictly convex complex finite-dimensional regime $2\le\dim_{\mathbb{C}}F<\infty$ (non-strictly-convex $\ell_\infty^2(\mathbb{C})$ has property~B).

\smallskip
\noindent\textbf{Search scope.}
The new operator results (Theorems~\ref{thm:rank1} and~\ref{thm:openext}, Corollaries~\ref{cor:rank}--\ref{cor:l2}, Propositions~\ref{prop:T0-dist} and~\ref{prop:T0-norm}, distinct from classical Proposition~\ref{prop:dual}) were not found in the searches logged across arXiv, Google Scholar, CORE, OEIS, Hexagon, and Stack Exchange. Sources not reached or not read in full: Acosta~\cite{acosta1999denseness} (abstract read; via~\cite{acosta2006denseness}), Ando~\cite{ando1978predual} (via~\cite{clouatre2016predual} and zbMATH metadata), Garnett~\cite{garnett2007bounded} (textbook metadata), rate-limited Semantic Scholar/OpenAlex citation lists, MathSciNet, journal versions of Lomonosov~\cite{lomonosov2000counterexample,lomonosov2001dual} (author preprints read in full), and print-only monographs. No Lean~4 proof of the operator results or of Proposition~\ref{prop:dual} depends on any external citation; in the written exposition, only Fact~(b) cites F.\ and M.\ Riesz (replaced in Lean~4 by direct factorization) and Section~\ref{sec:limits} invokes Bourgain~\cite{bourgain1977dentability} for RNP.

\smallskip
\noindent\textbf{Formalization scope.}
All $6$ main results (Theorems~\ref{thm:rank1} and~\ref{thm:openext}, Corollaries~\ref{cor:rank}--\ref{cor:propB}, Proposition~\ref{prop:T0-dist}) and all $5$ supporting results (Proposition~\ref{prop:dual}, Corollaries~\ref{cor:nondense}--\ref{cor:l2}, Proposition~\ref{prop:T0-norm}), comprising $11$ of $11$ compared declarations in \texttt{comparator.json}, are proved in the pure-kernel Lean~4 package \texttt{Complex\penalty5000{}Hardy\penalty5000{}Quotient} ($115$ explicitly axiom-checked theorems in \texttt{Verify.lean}; $9$ hypothesis witnesses and $16$ calibration tests, $25$ theorems in \texttt{Sanity.lean}). Notably, \texttt{Sanity.lean} formalizes Lindenstrauss's~\cite{lindenstrauss1963operators} property~B negative calibration on strictly convex $c_0(\mathbb{N},\mathbb{C})$ with norm $(\|f\|_\infty^2+\|f\|_{L^2(\mu)}^2)^{1/2}$ ($\mu=\sum_{n\ge 0}2^{-n}\delta_n$), where every norm-attaining operator from $c_0$ kills some basis vector $e_n$, keeping distance $\ge 1$ from the canonical inclusion. Unlike that canonical-inclusion non-approximation argument, which relies on an infinite-dimensional target, Theorem~\ref{thm:rank1} and Corollary~\ref{cor:rank} force every nonzero norm-attaining operator from $X$ into any strictly convex complex Banach target to have complex rank one, already in complex dimension two. The Section~\ref{sec:cor-prop} $\ell_p^2(\mathbb{C})$ remark, the Section~\ref{sec:T0} envelope remark, the Section~\ref{sec:limits} boundary examples, and Tables~\ref{tab:lp} and~\ref{tab:diag} lie outside Lean.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Complex\penalty5000{}Hardy\penalty5000{}Quotient} ($116$ public declarations axiom-checked in the sealed snapshot, plus $7$ generated lemmas; $115$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 11/11 exact (automated check only). Witness module (Sanity.lean via ComplexHardyQuotient/receipt.json): 9 of 9 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($13$ definitions, $11$ theorem signatures), $9$ of $9$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/finite-rank-complex-hardy-quotient}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}24-\allowbreak{}000143}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:rank1}: Rank-one rigidity at extreme points & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}rank\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}attains\allowbreak{}Norm\_\allowbreak{}extreme\allowbreak{}Point} \\
Corollary~\ref{cor:rank}: Rank bound for strictly convex targets & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}rank\_\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}NA\_\allowbreak{}strict\allowbreak{}Convex} \\
Corollary~\ref{cor:closure}: Closure exclusion for finite rank & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}closure\_\allowbreak{}NA\_\allowbreak{}of\_\allowbreak{}finite\_\allowbreak{}rank\_\allowbreak{}ge\_\allowbreak{}two} \\
Corollary~\ref{cor:propB}: Failure of Lindenstrauss's property~B & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}not\_\allowbreak{}has\allowbreak{}Property\allowbreak{}B\_\allowbreak{}strict\allowbreak{}Convex} \\
Theorem~\ref{thm:openext}: Open sets of extreme points & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}exists\_\allowbreak{}rank\_\allowbreak{}two\_\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}closure\_\allowbreak{}NA\_\allowbreak{}of\_\allowbreak{}open\_\allowbreak{}extreme\allowbreak{}Points} \\
Proposition~\ref{prop:T0-dist}: Exact distance from $T_0$ to $\mathrm{NA}$ & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}inf\allowbreak{}Dist\_\allowbreak{}explicit\allowbreak{}Op\allowbreak{}T0\_\allowbreak{}NA\_\allowbreak{}eq\_\allowbreak{}one} \\
Proposition~\ref{prop:dual}: Dual pairing and explicit operator $T_0$ & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}dual\_\allowbreak{}isometry\_\allowbreak{}HInfty\_\allowbreak{}and\_\allowbreak{}explicit\allowbreak{}Op\allowbreak{}T0} \\
Corollary~\ref{cor:nondense}: Non-density for strictly convex targets & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}not\_\allowbreak{}dense\_\allowbreak{}NA\_\allowbreak{}strict\allowbreak{}Convex} \\
Corollary~\ref{cor:lp}: Finite-dimensional $\ell_p^n(\mathbb{C})$ specialization & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}not\_\allowbreak{}has\allowbreak{}Property\allowbreak{}B\_\allowbreak{}pi\allowbreak{}Lp} \\
Corollary~\ref{cor:l2}: Specialization to $\ell_2^2(\mathbb{C})$ & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}not\_\allowbreak{}has\allowbreak{}Property\allowbreak{}B\_\allowbreak{}euclidean\allowbreak{}Two} \\
Proposition~\ref{prop:T0-norm}: Exact operator norm of $T_0$ & Lean Kernel & \texttt{Complex\allowbreak{}Hardy\allowbreak{}Quotient.\allowbreak{}norm\_\allowbreak{}explicit\allowbreak{}Op\allowbreak{}T0} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

All $6$ main results and $5$ supporting statements ($11$ of $11$ compared declarations in \texttt{comparator.json}) mapped in the formal verification summary are verified by the Lean~4.35 kernel in the package \texttt{Complex\penalty5000{}Hardy\penalty5000{}Quotient}, with zero \texttt{sorry} in the proof modules, zero \texttt{\mbox{native\_}\allowbreak{}\mbox{decide}}, and only the standard axioms \texttt{propext}, \texttt{\mbox{Classical.}\allowbreak{}\mbox{choice}}, and \texttt{Quot.sound}. Mechanical Palomar Comparator verification of \texttt{Solution.lean} against \texttt{Challenge.lean} runs after submission to Palomar. The public repository \url{https://github.com/mathdiscoveries/finite-rank-complex-hardy-quotient} holds the Lean package, its kernel-check receipt and statement-fidelity record, and \texttt{compute.py}; the result page is \url{https://mathdiscoveries.org/results/finite-rank-complex-hardy-quotient}.

\medskip
\noindent\textbf{Use of AI.}
This finding, its Lean~4 formalization, its computations, and this manuscript were generated and checked by AI systems operating under human problem selection and curation. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{eta_samples}{50}{%
  \ifstrequal{#1}{hd_l1_norm}{1.0000}{%
  \ifstrequal{#1}{hd_meas_e}{0.5000}{%
  \ifstrequal{#1}{hd_val_l1}{1.0000}{%
  \ifstrequal{#1}{lp_p8_norm}{1.0905}{%
  \ifstrequal{#1}{lp_p8_rel_gap}{0.9170}{%
  \ifstrequal{#1}{n_grid}{8192}{%
  \ifstrequal{#1}{rl_cplx_norm}{1.4139}{%
  \ifstrequal{#1}{rl_midpoint_exact}{1.4139}{%
  \ifstrequal{#1}{rl_real_norm}{1.0000}{%
  \ifstrequal{#1}{rl_val1}{1.0000}{%
  \ifstrequal{#1}{t3_ctrl_slack}{-0.0339}{%
  \ifstrequal{#1}{t3_exact_peak}{1.004988}{%
  \ifstrequal{#1}{t3_far_cap}{0.9850}{%
  \ifstrequal{#1}{t3_far_exact}{0.983939}{%
  \ifstrequal{#1}{t3_quad_peak}{1.0050}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{eta_samples}{fifty}{%
  \ifstrequal{#1}{n_grid}{eight thousand one hundred ninety-two}{%
  \textbf{[MISSING WORD: #1]}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{diagnostics}{%
Props.~\ref{prop:T0-dist},~\ref{prop:T0-norm} ($T_0 : X \to \ell_2^2(\mathbb{C})$) & $\sqrt{2} \approx 1.4142$ & $1$ (exact) & Rank-2 excluded \\
Sec.~\ref{sec:limits} (real-linear $\to \ell_2^2(\mathbb{R})$) & $1.0000$ (complex: $1.4139$) & $1.0000$ at $Q g$ & Rank-2 attains \\
Sec.~\ref{sec:limits} (complex $\to \ell_1^2(\mathbb{C})$) & $1.0000$ & $1.0000$ at $Q g$ & Rank-2 attains \\
  }{%
  \ifstrequal{#1}{lp_family}{%
$4/3$ & $4.0000$ & $1.6818$ & $0.5946$ \\
$3/2$ & $3.0000$ & $1.5874$ & $0.6300$ \\
$2$ & $2.0000$ & $1.4142$ & $0.7071$ \\
$3$ & $1.5000$ & $1.2599$ & $0.7937$ \\
$4$ & $1.3333$ & $1.1892$ & $0.8409$ \\
$8$ & $1.1429$ & $1.0905$ & $0.9170$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}